\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype,enumitem,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Uniform Finite Survival for Reciprocal Mersenne Subsums at Exact Denominators},pdfauthor={C. M. Hong},pdfkeywords={Erdos problem 257, Lambert series, greedy expansions, exact denominators, binary carries}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\G}{\mathcal G}

\newcommand{\I}{\mathcal I}
\newcommand{\Ps}{\mathcal P}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\title[Uniform finite survival for reciprocal Mersenne subsums]{Uniform Finite Survival for Reciprocal Mersenne Subsums\\ at Exact Denominators}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{20 December 2026}
\begin{document}
\begin{abstract}
We count rational targets that survive the greedy subsum test for the weights $(2^d-1)^{-1}$. Put $q=2^{m+1}b$, where $m\ge10^6$ and $b$ is any odd positive integer. Through $\lfloor m^2/(100\log m)\rfloor$ steps the number of reduced fractions of exact denominator $q$ surviving in the full subsum interval differs from $\varphi(q)$ by a relative error at most $2^{-m/(200\log m)}$. The same relative bound holds in each prescribed initial word of length at most $\lfloor m/3\rfloor$, with the main term scaled accordingly. One may also prescribe the first $m$ decisions except for a single run of $\lfloor\sqrt m/2\rfloor$ positions. The fraction of fillings lost through $\lfloor m^{3/2}/9\rfloor$ steps is exponentially small in $\sqrt m$. We encode all first failures in an interval by a common congruence. Each auxiliary interval of earlier decisions has at most two possible words after the preceding reconstruction. The bounds apply to every translate of a dyadic grid. The two general estimates persist under perturbations bounded by $2^{-d^2-10}$ and leave infinite survival of a fixed rational open.
\end{abstract}
\maketitle

\section{The counting problem}
Erd\H{o}s problem 257 \cite{EP} asks whether every infinite subsum of $\sum_{d\ge1}(2^d-1)^{-1}$ is irrational. Any rational with even reduced denominator in the full subsum set would settle the question negatively, since finite sums have odd denominator. Here we count rational points at finite depths that grow with the power of two dividing the denominator.

Write $w_d=(2^d-1)^{-1}$, $T_i=\sum_{d>i}w_d$ and $E=T_0$. For $i\ge1$,
\begin{equation}\label{tail}
 2^{-i}<T_i=\sum_{j\ge1}\frac{2^{-ij}}{2^j-1}<w_i,\qquad
 2^iT_i-1<\frac1{2^i-1}.
\end{equation}
Given a remainder in $[0,T_{i-1}]$, skip $i$ if the remainder is at most $T_i$, take $i$ and subtract $w_i$ if it is at least $w_i$, and reject otherwise. Write $K_t$ for the points of $[0,E]$ surviving through $t$. A word $e=(e_1,\ldots,e_m)\in\{0,1\}^m$ specifies the interval
\[
 \I(e)=[V(e),V(e)+T_m],\qquad V(e)=\sum_{d=1}^m e_dw_d .
\]
These $2^m$ disjoint intervals make up $K_m$. This follows successively from the strict inequalities in \eqref{tail}. Their total length tends to one, and $\bigcap_{m\ge1} K_m$ is the full subsum set.

For $t\ge l$ and a prescribed word $P$ of length $l$ (possibly zero), let $A_t(q,P)$ count the reduced fractions of denominator exactly $q$ in $K_t\cap\I(P)$. Take $\I(\varnothing)=[0,E]$. Throughout, $\log$ is natural and $\log_2$ is to base two.

\begin{theorem}[Every odd part]\label{exact}
Let $k\ge1\,000\,001$, $m=k-1$, and $q=2^k b$ with $b$ any odd positive integer. For every word $P$ of length $l\le\lfloor m/3\rfloor$ and every integer $m\le t\le m^2/(100\log m)$,
\begin{equation}\label{exacteq}
 \left|\frac{A_t(q,P)}{2^{-l}\varphi(q)}-1\right|
     \le 2^{-m/(200\log m)}.
\end{equation}
In particular the bound holds for $b=1$.
\end{theorem}

The normalization is per unit length. For the empty word the proportion among all exact-denominator points of $[0,E]$ tends to $1/E$. Indeed, the reduced numerators occupy $\varphi(b)$ classes modulo $2b$, each giving a grid of spacing $2^{1-k}$. Thus the total count in $[0,E]$ is $E\varphi(q)+O(\varphi(b))$.

\subsection{Relation to earlier work}
Ringer \cite[Remark 9.11]{Ringer} describes the geometry of the subsum set. For each fixed rational $x>0$, twinheterodox \cite[Theorem 2]{Twin} proves that $x/2^j$ survives through $\lfloor j^{1+\delta(x)}\rfloor$ for all sufficiently large $j$, with $\delta(x)>0$. For $0<x\le1$ the proof takes $\delta=\gamma/2$ with $0<\gamma<1$, and for $x>1$ the reduction permits halving $\delta$ again \cite[\S\S2, 5--6]{Twin}. Thus the exponent obtained there is strictly below two. For this family $k=j+O_x(1)$, so our count reaches a greater depth, but it can miss the particular point $x/2^j$ at every level. Conversely, the threshold in that pointwise result depends on $x$ and gives no uniform count as the numerators vary. Neither conclusion gives the other directly.

The counting theorem in \cite[Theorem 1]{Counting} reaches $(\log_2 Q)^\beta$ for $2<\beta<5/2$ over denominators up to $Q$, and treats exact denominators $2p$ for almost all primes $p$ in a dyadic interval. Theorem~\ref{exact} has a shorter range in the dyadic case than that aggregate estimate, but no exceptional odd parts. A bounded-denominator asymptotic alone cannot isolate a particular power of two. Conversely, the present result requires $k$ large and gives no estimate for $2p$ with $p$ an odd prime. The permanent survival results of \cite{Conditional} require additional hypotheses on primes.

The opening of Lemma~\ref{block} follows \cite[\S2, equations (3)--(5)]{Twin} for the ordinary weights. We append the skipped term, bound the excess and read the binary copies modulo one. Section~3 of that paper compares the same choices at different spacings, and Section~5 chooses test positions shared by all potential failures in a dyadic range. The test in \cite[\S1]{Selected} already uses a single position for a range of failure depths. Here we retain a window of binary places in a common congruence for the whole range. To count the compatible words, we reconstruct earlier intervals in descending multiplier order at a cost of one bit each, and use prime multipliers to isolate the omitted digits from all indirect occurrences.

\section{Translated grids and free positions}\label{gridsec}
Let $\theta\in[0,1)$ and $\G_{m,\theta}=2^{-m}(\Z+\theta)$. For each word $e$ of length $m$ use its representative
\begin{equation}\label{rep}
 x_\theta(e)=2^{-m}\bigl(\lceil 2^m V(e)-\theta\rceil+\theta\bigr)
 \in [V(e),V(e)+2^{-m}).
\end{equation}
It belongs to $\I(e)$ by \eqref{tail}. If $\theta=1/2$ its reduced denominator is $2^{m+1}$.

Fix a set $S\subseteq\{1,\ldots,m\}$ of free positions and prescribe the other digits arbitrarily. Denote the $2^{|S|}$ compatible words by $\mathcal W$ and their union of intervals by $\I(\mathcal W)$. Define
\[
 \begin{split}
 L_t&=2^{-|S|}\#\{e\in\mathcal W:x_\theta(e)\notin K_t\},\\
 B_t&=\#\bigl(\G_{m,\theta}\cap\I(\mathcal W)\cap K_t\bigr)\qquad(t\ge m).
 \end{split}
\]
Thus $L_t$ is a fraction of words and $B_t$ counts all surviving grid points. They depend on the phase and prescription. All ensuing estimates are uniform in both. A bound on $L_t$ remains valid if more positions are made free, by averaging over the extra choices.

\begin{theorem}[Two choices of free positions]\label{free}
The following bounds hold for every phase and every prescription outside $S$.
\begin{enumerate}[label=(\roman*)]
\item\label{short} For $m\ge10^6$ let $H=\lceil3\log_2m\rceil$, $s=\lfloor\sqrt m/2\rfloor$ and $S=\{m-2H-s+1,\ldots,m-2H\}$. For $m\le t\le m^{3/2}/9$,
\[
 L_t\le 2^{-\sqrt m/4},\qquad |2^{-s}B_t-1|\le 2^{-\sqrt m/4}.
\]
\item\label{long} For a positive integer $g$ write $M=m/g$ and let $S=\{d:m/3<d\le m,\ g\mid d\}$. For $M\ge10^6$ and $m\le t\le mM/(100\log M)$,
\[
 L_t\le 2^{-M/(200\log M)},\qquad
 |2^{-|S|} B_t-1|\le 2^{-M/(200\log M)}.
\]
In particular $g=1$ allows the entire first third of the word to be prescribed.
\end{enumerate}
\end{theorem}
The second assertion allows $g$ to grow. For example, with $g=\lfloor\log m\rfloor$ one leaves $O(m/\log m)$ positions open and reaches a depth of order $m^2/(\log m)^2$.

\begin{lemma}[Second grid points]\label{duplicates}
For $m\ge 4$, put $r=\#(S\cap[\lfloor m/2\rfloor+2,m-1])$. Then
\begin{equation}\label{twosided}
 1-L_t\le 2^{-|S|} B_t\le 1+2^{-r}\qquad(t\ge m).
\end{equation}
\end{lemma}
\begin{proof}
The lower bound counts the distinct representatives. At depth $m$ every interval contains at most two points of the grid. A second one requires $\{\,\theta-2^m V(e)\,\}\in[0,\eta]$, where $\eta=2^mT_m-1<1/(2^m-1)$ and braces denote fractional part.

Fix the digits outside the $r$ positions. The contribution of one of these positions $d$ to $2^m V(e)$, modulo one, is $e_d f_d$ with
\[
 f_d=\frac{2^{m-2d}}{1-2^{-d}},\qquad f_{d+1}<f_d/4 .
\]
Their total is less than $1/2$, since the largest possible term is at most $2^{-3}/(1-2^{-3})$ and subsequent terms decrease geometrically. At the first differing position $d$, two sums differ by more than $2f_d/3\ge (8/3)2^{-m}>\eta$. This also bounds their distance on the circle from below. At most one filling of the $r$ positions can give a second point. Therefore $B_t\le B_m\le2^{|S|}+2^{|S|-r}$.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{exact} from Theorem~\ref{free}]
Put $m=k-1$. The reduced points of denominator $2^kb$ are the disjoint union of $\G_{m,h/(2b)}$ over $0\le h<2b$ with $\gcd(h,2b)=1$. There are $\varphi(b)$ such phases. For any of them apply Theorem~\ref{free}\ref{long} with $g=1$, summing over any unprescribed digits through $\lfloor m/3\rfloor$. The main term per phase is $2^{m-l}$. Multiplication by $\varphi(b)$ gives $2^{-l}\varphi(q)$.
\end{proof}

\section{Recovering omitted digits from a block of first failures}\label{blocksec}

Fix integers $m<a\le b\le N$ and auxiliary integers $H,z$. In block parameters $b$ denotes the last depth of the block. Set
\begin{equation}\label{params}
 W=z-b,\qquad R=\fl{\frac{z}{m+1-H}},\qquad
 2^H>2N+8,\quad H<m,\quad W>H,\quad z+2H<2a .
\end{equation}
We will use these parameters only when the inequalities hold. In particular $R\ge1$. The following estimate counts first failures anywhere in one interval.

\begin{lemma}[Block estimate]\label{block}
Suppose $D$ is an integer with $W+2HR<D\le m$. Let $J\subseteq S\cap[D,m]$ and for each $d\in J$ choose a prime $p_d$ such that
\begin{equation}\label{prime}
                 b<p_d d\le z-H,
\end{equation}
with the products $p_dd$ pairwise distinct. Put $h=|J|$. For every prescription and phase,
\begin{equation}\label{loss}
                   L_b-L_{a-1}\le 2^{R-1-h}.
\end{equation}
\end{lemma}
\begin{proof}
Consider a representative $x=x_\theta(e)$ first rejected at some $n\in[a,b]$. Continue the word through $n-1$ by the greedy decisions and adjoin $e_n=1$ only for this calculation. The gap inequality implies
\[
 U=\sum_{d\le n}e_dw_d=x+\delta,\qquad
 0<\delta<w_n-T_n<w_n-2^{-n}.
\]
In particular $2^z\delta<1$ since $z<2n$ and $w_n-2^{-n}=2^{-2n}/(1-2^{-n})$.

\smallskip\noindent\emph{A common congruence.}
Expand $w_d=\sum_{j\ge1}2^{-jd}$ and multiply by $2^z$. Terms with $jd\le b$ vanish modulo $2^W$. Those with $jd>z$ contribute at most one per $d$, hence at most $N$ in total. Since $d\le n\le b$, retained terms have $j\ge2$. Conversely, $j\ge2$ and $jd\le z$ imply $d<a$, so every retained digit is genuine and the range no longer involves $n$. We obtain
\begin{equation}\label{root}
 F=\sum_{\substack{j\ge2,\ d\ge1\\ b<jd\le z}} e_d2^{z-jd}
       \equiv 2^zx+u\pmod {2^W},\qquad -N\le u<1.
\end{equation}
Congruence for reals means that the difference is an integer multiple of the modulus. The value of $2^zx$ modulo $2^W$ depends only on $\theta$, since $b\ge m$.

\smallskip\noindent\emph{Reconstructing the earlier intervals.}
Record all free digits outside $J$. For $r=R,R-1,\ldots,2$ process the integer interval
\[
 A_r=\max(m+1,\lfloor b/r\rfloor+1),\qquad B_r=\lfloor z/r\rfloor+H .
\]
Skip empty intervals. For a nonempty one write $A=A_r$, $B=B_r$, $\ell=B-A+1$. We have $B<a$ by \eqref{params}. Also $W+2Hr<D\le m<b$, so $B+H\le z/r+2H<2b/r<2A$.

At scale $2^B$ the first copies of the selected terms through $B$ contribute, modulo $2^\ell$, the binary integer $I=\sum_{d=A}^{B}e_d2^{B-d}$. The relevant repeated copies form
\[
 C=\sum_{\substack{j\ge2,\ d\ge1\\ A\le jd\le B+H}}e_d2^{B-jd}.
\]
All the digits in $C$ are known at this stage. Indeed $d<A$ and $b<rjd\le z+2Hr$. If $d\le m$, membership in $J$ would force $rj=p_d$, since $(b,z+2HR]$ has length less than $d$ for such a member and already contains $p_dd$. This is impossible because $rj$ is composite. If $d>m$ then
\[
 \frac b{rj}<d\le \frac z{rj}+\frac{2H}{j}\le\frac z{rj}+H .
\]
It follows from $d\ge m+1$ that $rj\le R$, and $d$ lies in $[A_{rj},B_{rj}]$, which has already been processed.

The remainder after step $B$ lies in $[0,T_B]$. Terms with $jd<A$ vanish modulo $2^\ell$, and copies with $jd>B+H$ from $d\le B$ contribute at most $B2^{-H}$. Hence
\begin{equation}\label{two}
 I\equiv 2^Bx-C-v\pmod{2^\ell},\qquad
 0\le v\le 2^BT_B+B2^{-H}<2,
\end{equation}
where the last inequality follows from \eqref{tail}, $B\ge2$ and $B\le N$. As $A-1\ge m$, the phase determines $2^Bx$ modulo $2^\ell$. An arc of length less than two contains at most two integer residues. One bit indicating the rank among these residues in $[0,2^\ell)$ determines $I$ and the entire interval of digits. If intervals overlap, any true word agrees on the overlap.

\smallskip\noindent\emph{Recovering the omissions.}
For every $d>m$ occurring in \eqref{root}, $j\le R$ and $d\in[A_j,B_j]$. Thus all digits in $F$ outside $J$ are known. Each $d\in J$ occurs just once, with coefficient $2^{z-p_dd}$. The exponents are distinct and lie between $H$ and $W-1$. Distinct missing words give distinct residues that are multiples of $2^H$ before addition of the known contribution. Their distances on the circle of circumference $2^W$ are at least $2^H$. The allowed arc in \eqref{root} has length $N+1<2^H$, so at most one missing word can work.

This gives an injection from the words rejected in the block into at most $2^{|S|-h}2^{R-1}$ strings. Unneeded bits may be padded with zeros. The decoder uses $a,b$ but never the value of $n$. Division by $2^{|S|}$ proves \eqref{loss}.
\end{proof}

For a partition of $(m,N]$ into integer blocks, the left sides of \eqref{loss} telescope. We may change $J$ and the auxiliary parameters with the block. The phase, prescribed positions and free set stay fixed.

\section{A short run of free digits}\label{aligned}
Let $P_*$ be a prime and set
\[
 U_0=m-2H,\quad L_0=U_0-s+1,\quad S=[L_0,U_0]\cap\Z,\quad N=P_*L_0-1.
\]
For each prime $p\le P_*$, in increasing order, use the parameters
\begin{equation}\label{align}
 b=pL_0-1,\qquad z=pU_0+H,\qquad J=S,\qquad D=L_0 .
\end{equation}
Take $a=m+1$ for $p=2$ and $a=p^{-}L_0$ otherwise, where $p^-$ is the preceding prime. Each product $pd$ for $d\in S$ is in $(b,z-H]$, and
\[
 R=\fl{\frac{p(m-2H)+H}{m+1-H}}\le p-1 .
\]
Whenever the blocks and parameters satisfy Lemma~\ref{block}, at most $2^{p-2}$ of the $2^s$ words first fail in the block for $p$. Therefore
\begin{equation}\label{psum}
 L_N\le2^{-s}\sum_{p\le P_*,\ p\ {\rm prime}}2^{p-2}<2^{P_*-1-s}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{free}\ref{short}]
Take $H,s$ as in the statement. By Bertrand's postulate choose $\sqrt m/8<P_*\le\sqrt m/4$. Since $m\ge10^6$, we have $H\le5\log m\le0.07\sqrt m$, $L_0\ge0.999m$ and $2^H\ge m^3>2N+8$. For every prime $p\le P_*$ we have $W=p(s-1)+H+1$ and
\[
 W+2HR\le P_*(s-1)+H+1+2HP_*<0.17m<L_0 .
\]
For $p=2$, $z+2H=2m-H<2a$. For larger $p$ the preceding prime satisfies $p\le2p^{-}-1$, again by Bertrand's postulate. Hence $2a-z-2H\ge U_0-2p^{-}(s-1)-3H>0$. This verifies the remaining conditions. Since $N\ge0.999m^{3/2}/8-1\ge m^{3/2}/9$ and $P_*-1-s\le-\sqrt m/4$, \eqref{psum} bounds $L_t$ in the required range. All $s$ positions qualify in Lemma~\ref{duplicates}, giving the second bound.
\end{proof}

\begin{corollary}[A bounded number of free digits]\label{fixed}
For every fixed $\lambda>1$ and $0<\epsilon<1$ there is an integer $s$ independent of $m$ such that, for all sufficiently large $m$, leaving just $s$ consecutive positions open gives $L_{\lfloor\lambda m\rfloor}<\epsilon$ for every phase and prescription.
\end{corollary}
\begin{proof}
Fix a prime $P_*>\lambda$ and choose $s$ with $2^{P_*-1-s}<\epsilon$. Use $H=\lceil3\log_2m\rceil$ in \eqref{align}. The same inequalities now have $W+2HR=O_{P_*,s}(\log m)$ and $N/m\to P_*$. Apply \eqref{psum}.
\end{proof}

\section{Free positions in a progression}\label{progression}
\begin{proof}[Proof of Theorem~\ref{free}\ref{long}]
Take $M=m/g\ge10^6$, $N=\lfloor mM/(100\log M)\rfloor$, $H=\lceil3\log_2 m\rceil$, $W=\lfloor m/6\rfloor$ and $D=\lfloor m/3\rfloor+1$. Partition $(m,N]$ into consecutive blocks of $\lfloor m/2\rfloor$ integers, allowing a shorter final block. Set $z=b+W$. Since $H\le5\log m\le m/10^4$ and $b-a<m/2$, we have $z+2H<2a$. Also $2^H\ge m^3>2N+8$ and
\[
 R\le\frac{M/(100\log M)+1/6}{1-10^{-4}}
 \le \frac{M}{90\log M}.
\]
Here $M/\log M>70\,000$. Since $M/\log M\le m/\log m$, we get $W+2HR\le m/6+m/9<D$.

For a block with right endpoint $b$, put $y=b/m$ and
\[
 \Ps_b=\{p\text{ prime}:z/m<p\le3b/m\}.
\]
Mark an integer $u$ in $(b/g,(z-H)/g]$ if it has a prime divisor in $\Ps_b$. For each mark choose one such divisor $p$ and take $d=g(u/p)$. Then $m/3<d<m$, $d\in S$ and $pd=gu$ satisfies \eqref{prime}. Two distinct marks cannot yield the same $d$, since their products are in an interval of length less than $d$. Thus the number $h$ of marks is available in Lemma~\ref{block}.

Put $X=4y/3$. Every prime $p$ in $(X,2X]$ belongs to $\Ps_b$ and satisfies $p\le 8M/(300\log M)<M/56$. The interval of $u$ has length $(W-H)/g\ge M/7$, so it contains at least $M/(7p)-1\ge M/(8p)$ multiples of $p$. We claim
\[
                          h\ge \frac M{60\log M}.
\]
If $X<51$, Bertrand's postulate gives a prime in $(X,2X]$ (use $2$ for $X<2$). This gives $h\ge M/816\ge M/(60\log M)$.

For $X\ge51$, write $\vartheta(x)=\sum_{p\le x}\log p$. Rosser and Schoenfeld \cite[p.~71, Theorem~9, (3.32), and Theorem~10, last column]{RS} give $\vartheta(X)<1.01624X$ and $\vartheta(2X)>0.84(2X)$ since $2X\ge102$. Hence $\vartheta(2X)-\vartheta(X)>(1.68-1.01624)X=0.66376X$. Count the pairs $(u,p)$ with $p\mid u$ and $X<p\le2X$, weighting each by $\log p$. Each marked $u$ contributes at most $\log u\le 2\log M$ because $u\le z/g\le M^2$. Thus
\[
 2h\log M\ \ge\sum_{X<p\le2X}\frac M{8p}\log p
 \ \ge\frac M{16X}\bigl(\vartheta(2X)-\vartheta(X)\bigr)
 \ >\frac{0.66M}{16}.
\]
This proves the claim without a multiplicity estimate for individual marks.

Consequently $h+1-R\ge M/(180\log M)$. There are at most $M$ blocks, since $\lfloor m/2\rfloor\ge m/3$ and $3M/(100\log M)+1<M$. For $M\ge10^6$,
$\log_2 M\le M/(1800\log M)$, as follows at $10^6$ and then by monotonicity of $(\log M)^2/M$. Summing \eqref{loss} gives
\[
 L_t\le M\,2^{-M/(180\log M)}\le 2^{-M/(200\log M)} .
\]
Finally $r\ge M/2-3$ in Lemma~\ref{duplicates}, giving the asserted two-sided estimate.
\end{proof}

\section{Explicit estimates and verification}\label{finite}
\begin{proposition}\label{examples}
Let $m=1\,000\,000$. For every phase and every assignment outside $S$, the following upper bounds hold for the fraction $L_N$ of representatives lost.
\begin{center}\normalfont\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Free positions $S$ & $|S|$ & $N$ & Upper bound for $L_N$\\
\midrule
$999\,933\le d\le999\,948$ &16&16\,998\,860&$35\,371/2^{16}$\\
$999\,917\le d\le999\,948$ &32&16\,998\,588&$35\,371/2^{32}$\\
$m/3<d\le m$, $5\mid d$ &133\,334&3\,000\,000\,000&$2^{-169}$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
For the first two assertions take $P_*=17$ and $H=26$ in \eqref{align}. For both choices of $s$ we have $R=p-1$, $W+2HR\le17\cdot31+27+52\cdot16<L_0$ and $2^H>2N+8$. Also $z+2H=2m-H<2a$ for $p=2$, while $U_0-2p^{-}(s-1)-3H>0$ for every preceding prime $p^-\le13$. The following table gives all blocks for $s=32$. For $s=16$, each $b$ increases by $16p$ and the next block starts at the new $b+1$.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $a$ & $b$ & Auxiliary bits & Maximum number lost\\
\midrule
2 & 1\,000\,001 & 1\,999\,833 & 0 & 1\\
3 & 1\,999\,834 & 2\,999\,750 & 1 & 2\\
5 & 2\,999\,751 & 4\,999\,584 & 3 & 8\\
7 & 4\,999\,585 & 6\,999\,418 & 5 & 32\\
11 & 6\,999\,419 & 10\,999\,086 & 9 & 512\\
13 & 10\,999\,087 & 12\,998\,920 & 11 & 2\,048\\
17 & 12\,998\,921 & 16\,998\,588 & 15 & 32\,768\\
\midrule
& & & Total &35\,371\\
\bottomrule
\end{tabular}
\end{center}
The sum in \eqref{psum} proves both assertions without machine computation.

For the last row take $N=3\cdot10^9$, $H=33$, $W=134\,000$, $D=333\,334$ and $g=5$. Use $5\,998$ blocks of length $500\,000$ as in Section~\ref{progression}. We have $R\le3000$, $W+2HR\le332\,000<D$ and $z+2H<2a$. Each $b$ is a multiple of five. At this endpoint count the integers
\begin{equation}\label{calc}
 u=b/5+i,\quad 1\le i\le26\,793,\qquad
 p\mid u\text{ for some prime }p\text{ with } b+134\,000<mp\le3b .
\end{equation}
Call the count $h_b$ and put $\sigma_b=h_b+1-\lfloor(b+134\,000)/999\,968\rfloor$. The exact integer checks in the supplement give
\begin{equation}\label{intresult}
 \min_b\sigma_b=170,\qquad
 2^{K-170}<\sum_b 2^{K-\sigma_b}<2^{K-169},\qquad K=26\,793 .
\end{equation}
For example, $b=2\,987\,500\,000$ gives $h_b=3156$, $R=2987$. The upper bound in \eqref{intresult} and Lemma~\ref{block} prove the last row. The lower bound concerns the sum of estimates alone.
\end{proof}

At phase $1/2$ the second row guarantees at least $4\,294\,931\,925$ distinct reduced fractions of denominator $2^{1\,000\,001}$ for \emph{each} assignment of the other $999\,968$ positions. Lemma~\ref{duplicates} also shows that at most $2^{32}+1$ points of this denominator lie in those initial intervals. The third row remains valid if all multiples of five above $m/4$ are left free.

\subsection{An explicit exact-denominator count}
Put $m=10^6$, $q=2^{1\,000\,001}b$ for any odd positive $b$, and $l\le333\,333$. For every $P$ of length $l$ and every $m\le t\le3\,000\,000\,000$,
\begin{equation}\label{concrete}
 1-2^{-169}\le\frac{A_t(q,P)}{2^{-l}\varphi(q)}\le1+2^{-499\,998}.
\end{equation}
Indeed, free all positions after $l$ by averaging the third row of Proposition~\ref{examples} over the additional choices. Lemma~\ref{duplicates} then has $r=999\,999-500\,002+1=499\,998$. Sum \eqref{twosided} over the $\varphi(b)$ phases as in the proof of Theorem~\ref{exact}.

\subsection{Reproduction}
The first integer check sieves the offsets in \eqref{calc}, marking an offset just once even if several primes divide $u$. The second uses trial division to generate the primes and constructs their periodic masks by geometric sums. It forms the union by bitwise disjunction. The two programs compare every value of $h_b$, $R$ and $\sigma_b$ against the same table. Their exact sums use rational and integer arithmetic respectively. No enumeration of the grid of denominator $2^{1\,000\,001}$ is required.

An additional test checks the spacing in Lemma~\ref{duplicates} through $m=30$ and compares the phase decomposition with direct reduced-numerator counts on nine small grids.

A separate test puts representatives in known gaps at $n=260,380,457,458,600,686$ with $m=256$ and six free digits. For each $n$ it uses three initial fillings. The target is the selected prefix sum through $n-1$ plus $2^{-n}+(2/3)4^{-n}$, strictly between the gap endpoints by geometric expansion. Holding the resulting phase fixed, the program tests all 64 fillings using outward error bounds. These examples test the reconstruction mechanism. The general proofs do not rely on them.

\subsection{A benchmark from length}
With $B_t$ as in Section~\ref{gridsec}, integration over a uniform phase gives
\[
 2^{-|S|}\int_0^1(B_m-B_t)\,d\theta
 =2^m T_m-2^t T_t
 =\frac{2^{-m}-2^{-t}}{3}+O(4^{-m}).
\]
Indeed a grid averaged over its translation counts $2^m$ times length, and each initial interval contains $2^{t-m}$ disjoint intervals of length $T_t$. For $m=k-1$ and $t\ge2m$ the mean loss per word is of order $2^{-k}$. This is a benchmark for the uniform bound $2^{-m/(200\log m)}+2^{-r}$ furnished by Theorem~\ref{free}\ref{long} with $g=1$ and Lemma~\ref{duplicates}. It gives no lower bound for a particular phase.

An exhaustive check of the $6\,738\,966$ nonintegral reduced dyadics $j/2^k\in[0,E]$ with $1\le k\le22$ finds six first failures at $k<n\le50$. The pairs $(k,n)=(15,16),(15,17),(17,18)$ each occur twice. Two further points fail at $n=k=18$. The latter count matters when the starting depth is $k-1$. These small grids are outside the range of Theorem~\ref{exact}.

\section{Prime factors, dyadic witnesses and the infinite problem}
\subsection{A finite Euler product}
The marking procedure admits an exact calculation over a full period. Fix a finite set of primes $\Ps$, let $Q=\prod_{p\in\Ps}p$, and choose $u$ uniformly modulo $Q$. For a finite set of integer shifts $A$, the Chinese remainder theorem gives
\[
 \Pr\bigl(\gcd(u+j,Q)=1\text{ for all }j\in A\bigr)
 =\prod_{p\in\Ps}\left(1-\frac{\nu_p(A)}p\right),\qquad
 \nu_p(A)=\#(A\bmod p).
\]
Each prime excludes precisely $\nu_p(A)$ classes. If $h(u)$ counts the marked elements of $u+I$ for a finite set $I$ of offsets, expanding the product of one plus each miss indicator gives
\[
 \mathbb E_{u\bmod Q} 2^{-h(u)}
 =2^{-|I|}\sum_{A\subseteq I}\prod_{p\in\Ps}\left(1-\frac{\nu_p(A)}p\right).
\]
For $\Ps=\{3,5,7\}$ the simultaneous miss probabilities at distances one and three are $1/7$ and $2/7$, respectively. This elementary identity averages over translations for a fixed prime set. In \eqref{calc} the translation is specified and the set of primes varies. The identity supplies no joint distribution for the carries in \eqref{two}.

\subsection{A consequence for first rejections}
There is an exact-denominator analogue of the alternative in \cite[Corollary 2]{Counting}.
\begin{corollary}\label{dyadic}
Either the subsum set contains a nonintegral dyadic rational or, for every $k\ge1\,000\,001$, there is a rational of reduced denominator $2^k$ first rejected at some $n>(k-1)^2/(100\log(k-1))$. The latter assertion holds inside every word of length $\lfloor(k-1)/3\rfloor$. In particular, in the second case there are arbitrarily large first-rejection depths $n$ with a dyadic witness of denominator at most $2^{C\sqrt{n\log n}}$ for an absolute $C$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{exact} with odd part one. The count at depth $\lfloor(k-1)^2/(100\log(k-1))\rfloor$ is positive in every indicated interval. In the absence of such a dyadic subsum, any one of these survivors eventually fails. The bound follows from $k-1<10\sqrt{n\log(k-1)}$ and $k<n$.
\end{proof}

The aggregate bound in \cite{Counting} gives a smaller exponent with the denominator allowed to vary. Here its exact value is specified before the search for a first rejection. For fixed $m$ the saving $h$ in Lemma~\ref{block} cannot exceed $|S|$. Even a hypothetical cost of zero auxiliary bits would leave each numerical upper bound at least $2^{-|S|}$. Summing such bounds over infinitely many blocks cannot establish permanent survival. The changing denominator in Corollary~\ref{dyadic} is essential to the argument.

\subsection{Stability under changes to the weights}
The following observation gives a separate reason that finite estimates of this strength do not decide the infinite question. It adapts the perturbation argument of \cite[Theorem 8]{Counting}. The prescribed positions allow us to absorb the perturbations through the first third of the word exactly.

\begin{proposition}\label{stable}
Replace $w_d$ by $\widetilde w_d=w_d+\epsilon_d$ with $|\epsilon_d|\le 2^{-d^2-10}$. Theorems~\ref{exact} and~\ref{free} remain valid with the corresponding sums, tails, representatives and survival intervals. Within this class, even for rational weights of odd reduced denominator, both possibilities occur. There are sequences with every infinite subsum irrational and sequences admitting an infinite subsum of even reduced denominator.
\end{proposition}
\begin{proof}
The series expansions give $w_i-T_i\ge(2/3)4^{-i}$ and $T_i-2^{-i}\ge4^{-i}/3$. Since $\sum_{d\ge i}|\epsilon_d|\le2^{-i^2-9}$, the strict gaps, positivity and lower tail bound persist. For $i\ge10^6$, \eqref{tail} and the same tail estimate give $2^i\widetilde T_i-1<2\cdot2^{-i}$. In Lemma~\ref{duplicates}, for the high digits used there the sum of all scaled changes is at most $2^m\sum_{d>m/2}2^{-d^2-10}<2^{-m}/4$. The lower spacing $(8/3)2^{-m}$ thus still exceeds the excess length.

In the two applications of Lemma~\ref{block} all digits through $f=\lfloor m/3\rfloor$ are prescribed. Write $C_0=\sum_{d\le f}e_d\epsilon_d$. In \eqref{root} and \eqref{two} use $x-C_0$ in place of $x$ on the right. Its phase is determined by the prescription and $\theta$. Uniformly at all scales used there, the remaining perturbation contributes at most
\[
 \rho=2^{2N}\sum_{d>f}2^{-d^2-10}<2^{-m^2/10},
\]
since $N\le m^2/1000$ in both applications and $f+1>m/3$. The perturbed gap still gives $2^z\delta<1$ by $z+2H<2a$ and $\widetilde w_n-\widetilde T_n<2\cdot4^{-n}$. The allowed arc in \eqref{root} has length at most $N+1+2\rho<2^H$. In \eqref{two} its length is at most $2^B\widetilde T_B+B2^{-H}+2\rho<2$. The same injections and grid counts therefore apply.

For the two contrasting sequences invoke \cite[Theorem 8]{Counting}, where the constructions satisfy the stronger bounds $|\epsilon_d|\le 2^{-d^3-10}$. These imply the present bounds for every $d\ge1$.
\end{proof}

\section*{Use of AI tools}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. The author has reviewed the content and takes full responsibility for it.

\end{document}